\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{caption}
\usepackage{subcaption}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xspace}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{observation}{Observation}{Observations}

\newcommand{\BA}{\textup{\textsc{BottomAntipodal}}\xspace}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tagp}{\mathrm{tag}}

\title{Jumping Hardly Helps:\\[2pt] A Nearly Tight Lower Bound for Antipodal Jumps\\ on Acyclic Cubes}
\author{L\'{a}szl\'{o} Kozma\\Dresden University of Technology}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
An acyclic unique sink orientation (AUSO) of the $n$-dimensional cube orients its edges so that every face has a unique sink and there are no directed cycles. AUSOs are a common abstraction of linear programs over cubes, Markov decision processes and turn-based stochastic games. The algorithm \BA jumps from the current vertex to the antipodal vertex of the face spanned by its outgoing edges; for Markov decision processes it is Howard's policy iteration. Since every jump moves forward in the reachability order, \BA makes fewer than $2^n$ jumps, and a counting argument improves this to $(2+o(1))2^n/n$. The best lower bound, due to Schurr and Szabó, was of order $\sqrt2^{\,n}$, and Fibonacci growth, of order $\varphi^n$ with $\varphi=(1+\sqrt5)/2$, had been conjectured in a closely related setting.

We nearly close the gap, showing that \BA can make $2^{\,n-O(n^{2/3}(\log n)^{1/3})}$ jumps. Thus the exponential base of its worst-case running time is~$2$: up to a subexponential factor, jumping along all outgoing edges at once does not beat the trivial bound. 
\end{abstract}

\textbf{AI note:} The results were obtained through interaction with the generative AI tools GPT Astra 6.3 and Claude Opus 5.5.  
Both the technical ideas and the drafting of the article are due to the AI tools. The author reviewed and partly revised the manuscript, which is provided as a draft technical note, not intended for journal or conference publication.

\section{Introduction}\label{sec:intro}

\paragraph{Unique sink orientations.}
A \emph{unique sink orientation} (USO) of the $n$-dimensional cube $Q_n$ is an orientation of its edges such that every nonempty face has exactly one sink. USOs appeared in the work of Stickney and Watson~\cite{StickneyWatson78} as models of linear complementarity problems with P-matrices, and Szabó and Welzl~\cite{SzaboWelzl01} proposed them as an abstract model of optimization: an algorithm may \emph{evaluate} a vertex, which reveals the orientations of the $n$ edges at that vertex, and it has to find the global sink with as few evaluations as possible. A USO without directed cycles is an \emph{acyclic USO} (AUSO). AUSOs are equivalent to completely unimodal numberings of the cube~\cite{WilliamsonHoke88}, also known as abstract objective functions. They arise from linear programs whose feasible region is combinatorially a cube, from Markov decision processes (MDPs) with two actions per state, and from turn-based stochastic games with binary choices; e.g., see~\cite{GaertnerRuest05,Hollanders15}. Whether the sink of an AUSO can be found with polynomially many evaluations is a long-standing open problem; the best known algorithm, \textsc{RandomFacet}, uses $e^{O(\sqrt n)}$ evaluations in expectation~\cite{Gaertner02}.

\paragraph{The antipodal algorithm.}
For a vertex $v$, let $s(v)\subseteq[n]$ be the set of directions of the edges that leave $v$. Then $v$ is the unique source, the ``bottom'', of the face spanned by these edges, and the algorithm \BA~\cite{SchurrSzabo05} jumps to the vertex antipodal to $v$ in this face,
\[
  v\ \longmapsto\ v\oplus s(v);
\]
that is, it flips all outgoing coordinates at once (\cref{fig:cube}). For MDPs and games this is Howard's policy iteration~\cite{Howard60}, also known as \textsc{Switch-All}, which switches every improvable choice simultaneously. It is the most natural way of using all the information revealed by an evaluation, and it is very efficient in practice. Let $H(n)$ denote the maximum number of jumps that \BA makes before it reaches the sink, over all AUSOs of $Q_n$ and all starting vertices.

\begin{figure}[t]
  \centering
  \includegraphics{cube-run.pdf}
  \caption{An AUSO of $Q_3$, where $x_1x_2x_3$ denotes the vertex $\{k:x_k=1\}$. Starting at the global source $010$, \BA visits $010,101,011,001,000$ (dashed arrows). Four jumps are the maximum for $n=3$.}
  \label{fig:cube}
\end{figure}

\paragraph{Known bounds.}
Each jump leaves the source of a face for another vertex of that face, so it moves forward in the reachability order of the AUSO (\cref{lem:chain}); hence $H(n)<2^n$. Mansour and Singh~\cite{MansourSingh99} proved that Howard's algorithm needs $O(2^n/n)$ iterations on MDPs with $n$ states and two actions per state, Hollanders, Gerencsér, Delvenne and Jungers~\cite{HGDJ16} sharpened this to $(2+o(1))2^n/n$, and a short counting argument gives the same bound for $H(n)$ (\cref{cor:upper}). On the lower bound side, Schurr and Szabó~\cite{SchurrSzabo05} constructed AUSOs on which \BA makes $\Omega(\sqrt2^{\,n})$ jumps, and Hollanders~\cite{Hollanders15} improved the constant to about $\sqrt2^{\,n+2}$. Exponential lower bounds for Howard's algorithm are also known in more expressive settings~\cite{Friedmann09,Fearnley10}, but for AUSOs the base $\sqrt2$ has remained the best known.

\paragraph{A Fibonacci conjecture.}
Hansen~\cite{Hansen12} observed that the vertices visited by \BA, written as the rows of a $0/1$-matrix, form an \emph{order-regular} matrix (\cref{sec:OR}). Hansen and Zwick computed the maximum number $\OR(n)$ of rows of an order-regular matrix with $n$ columns for $n\le6$, found the Fibonacci numbers $2,3,5,8,13,21$, and conjectured that $\OR(n)=F_{n+2}$ for all $n$~\cite{GHDJ17}. Since $H(n)\le\OR(n)-1$, this would have given $H(n)=O(\varphi^n)$, where $\varphi=(1+\sqrt5)/2\approx1.618$. Gerencsér, Hollanders, Delvenne and Jungers~\cite{GHDJ17} showed that $\OR(7)=33$, strictly below $F_9$, but asked whether order-regular matrices may satisfy a bound similar to the $O(1.61^n)$ bound of Szabó and Welzl's Fibonacci seesaw. Recently, Goenka et al.~\cite{Goenka26} proved that on \emph{deterministic} MDPs with two actions per state, every policy iteration algorithm, and Howard's in particular, makes at most $\mathrm{poly}(n)\cdot\varphi^n$ iterations. For AUSOs, the values of $\OR(n)$ and a computer search give $H(n)=F_{n+2}-1$ for $n\le5$. So it was conceivable that $\varphi$ is the right base for AUSOs as well.

\subsection{Our result}

We show that the base is $2$.

\begin{theorem}\label{thm:main}
  \[
    2^{\,n-O(n^{2/3}(\log n)^{1/3})}\ \le\ H(n)\ \le\ (2+o(1))\,\frac{2^n}{n}.
  \]
  In particular, $\lim_{n\to\infty}H(n)^{1/n}=2$.
\end{theorem}

The upper bound is the known one, and the lower bound is new. So in the worst case, \BA visits a $2^{-o(n)}$ fraction of all vertices, and jumping along all outgoing edges at once is, up to a subexponential factor, no better than the trivial bound for any algorithm that moves forward in the reachability order. We point out three consequences.

\emph{AUSOs versus MDPs.} Together with the result of Goenka et al.~\cite{Goenka26}, \cref{thm:main} shows that, for Howard's algorithm, the AUSOs induced by deterministic MDPs with two actions per state are exponentially easier than general AUSOs. In particular, for large $n$ the AUSOs that we construct do not come from deterministic MDPs, and a proof of a Fibonacci-type bound for general MDPs would have to use properties beyond the AUSO abstraction.

\emph{Order-regular matrices.} Since $\OR(n)\ge H(n)+1$, order-regular matrices with $n$ columns can have $2^{n-o(n)}$ rows. So the Hansen--Zwick conjecture fails also asymptotically, and the question of~\cite{GHDJ17} has a negative answer. A more direct construction gives $\OR(n)\ge2^{\,n-O(\log n)}$, which we sketch in \cref{sec:OR}.

\emph{What remains.} Only a subexponential factor is left open: $\log_2H(n)$ is at least $n-O(n^{2/3}(\log n)^{1/3})$ and at most $n-\log_2n+O(1)$.

\subsection{Ideas and intuition}\label{sec:overview}

\paragraph{What a long run must look like.}
Every jump starts at the source of its jump face, so the run moves forward in the reachability order. Moreover, if a jump flips $k$ coordinates that the next jump does not flip, then at least $2^k-1$ vertices lie between the two jumps in this order (\cref{lem:packing}). A run with $2^{n-o(n)}$ jumps can therefore afford only $o(n)$ such coordinates per jump on average. On the other hand, most of its jumps flip about $n/2$ coordinates, because the outmap is a bijection. So such a run bounces back and forth between two slowly drifting sequences, formed by its even- and its odd-indexed vertices (\cref{rem:shape}). Our runs have exactly this shape.

\paragraph{Many pairs in one cube.}
Suppose that some AUSO of a $b$-dimensional cube contains $K$ pairs of vertices $(A_u,B_u)$, indexed by the elements $u$ of a set $\cW$, with the following properties.
\begin{enumerate}[label=(P\arabic*),ref=(P\arabic*),leftmargin=*]
  \item\label{P:jump} $s(A_u)=A_u\oplus B_u$; that is, the outgoing edges at $A_u$ span the smallest face containing $A_u$ and $B_u$, so \BA jumps from $A_u$ to $B_u$.
  \item\label{P:separate} The intervals $I_u=[A_u,B_u]$, consisting of the vertices on directed paths from $A_u$ to $B_u$, are mutually unreachable: if $u\neq v$, no vertex of $I_u$ reaches a vertex of $I_v$.
  \item\label{P:reverse} Reversing all edges inside $I_u$ only permutes the outmaps of the vertices of $I_u$, and afterwards \BA jumps from $B_u$ back to $A_u$.
\end{enumerate}
Then $L$ copies of this gadget can be chained into one long run (\cref{tab:run}). List the $K^L$ words of $\cW^L$ in a Gray code order $w_0,w_1,\dots$, so that consecutive words differ in one letter. The $i$th vertex $x_i$ of our run is, in every block $\lambda\in[L]$, the vertex $A_u$ if $i$ is even and $B_u$ if $i$ is odd, where $u=w_i(\lambda)$ is the $\lambda$th letter of $w_i$. In step $i$, every block whose letter does not change jumps between $A_u$ and $B_u$, and the one block whose letter changes jumps directly to its new value. To make this happen, we reorient one region of the cube around each $x_i$: the product of the intervals of the unchanged blocks, reversed if $i$ is odd, and of the whole cube of the changing block. By~\ref{P:separate} these regions stay apart, and by~\ref{P:reverse} reorienting them preserves the AUSO property. With $K=2^{b-o(b)}$ pairs in a gadget, the run has $2^{n-o(n)}$ jumps. The difficulty thus lies entirely in the gadget: a single AUSO has to accommodate almost $2^b$ pairs whose intervals are mutually unreachable and look alike from both ends.

\paragraph{Arrays and their shifts.}
Our pairs come from binary arrays $u=(u_0,u_1,\dots,u_d)$ with $m$ rows and $d+1$ columns, whose first and last columns are zero. The data coordinates of $A_u$ hold the array without its last column, $(u_0,\dots,u_{d-1})$, and those of $B_u$ the array without its first column, $(u_1,\dots,u_d)$; for $m=1$, these are the prefix and the suffix of a binary word. So $A_u$ and $B_u$ differ exactly where the array changes along its rows: in column $i$, in the rows $r$ where $u_{i-1}$ and $u_i$ differ. Moving from $A_u$ to $B_u$ means that every column copies its right neighbour. There are $2^{m(d-1)}$ arrays, and we use those with a prescribed number $c_i$ of changes between columns $i-1$ and $i$, for every $i$; this costs only a factor $(m+1)^d$.

\paragraph{Control coordinates force the shift.}
Since $A_u$ is the source of the face spanned by $A_u$ and $B_u$, it reaches all $2^{|D_u|}$ vertices of this face, and none of them may lead to a selected vertex of another array. We add $d$ control coordinates and use them to force every directed path between selected vertices to carry out the shift honestly, one column at a time. The control coordinates form a directed path of $d+1$ layers. In layer $j$, the data bits in columns $1,\dots,j$ copy from their left neighbours and those in columns $j+1,\dots,d$ from their right neighbours (\cref{fig:copy}), so that every flip makes a bit agree with one of its neighbours in the same row. Copying from the right moves disagreements between adjacent columns to the left, and the number $R_i$ of disagreements at or to the right of column $i$ can then only decrease. The control edge from layer $h-1$ to layer $h$ points forward only if every $R_i$ with $i>h$ is still at least its initial value $C_i$. This test fails as soon as a column to the right of $h$ has been touched prematurely, and keeping track of $R_h$ forces column $h$ to be shifted completely while in layer $h-1$, and never again. As a result, every directed path from $A_u$ to a selected vertex ends at $A_u$ or $B_u$, and $I_u$ is a thin chain of small cubes, one in each layer, linked by single control edges (\cref{fig:interval}). Along this chain the outmaps are symmetric, and reversing the chain merely permutes them. This gives~\ref{P:jump}--\ref{P:reverse}.

\paragraph{A local surgery principle.}
All reorientations rest on a simple fact: an acyclic orientation of a cube is a unique sink orientation if and only if its outmap is a bijection (\cref{lem:bijective}). Hence the edges inside a region of an AUSO may be reoriented at will, provided that the region is closed under directed paths, the new orientation inside it is acyclic, and the outmaps of its vertices are only permuted. Several regions can be treated at once if directed paths between them run in one direction only (\cref{lem:surgery}). This generalizes the lemma of Schurr and Szabó~\cite{SchurrSzabo05} on reorienting a face whose boundary edges all point inwards, which underlies earlier constructions. Our regions are neither faces nor nested.

\paragraph{Tags.}
The regions of different jumps must not interact. If the words $w_i$ and $w_j$ differ in at least three letters, then some block is unchanged in both steps and carries different letters, and~\ref{P:separate} keeps the two regions apart. For words within distance three, we add $O(\log K+\log L)$ tag coordinates: we colour the words so that words at distance at most three get different colours, and the vertex $x_i$ records the colour of $w_i$ by a code of fixed size, in one palette of tag coordinates for even $i$ and in another for odd~$i$.

\paragraph{Bounding the cost.}
Three kinds of waste determine the second-order term. Each block loses about $m+d$ coordinates to the zero boundary column and to the control coordinates, prescribing the number of changes loses about $d\log_2(m+1)$ more, and the tags take $O(\log K)=O(md)$ coordinates. With $m\approx d\log d$ and $L\approx d$ blocks, the total loss is $O(d^2\log d)$ in dimension $n\approx d^3\log d$, which gives \cref{thm:main}.

\paragraph{An earlier approach.}
In Hollanders' construction~\cite{Hollanders15}, the jump faces of the run share a common vertex. We observe that runs with this property make at most $2F_{n+1}=O(\varphi^n)$ jumps (\cref{prop:centred}). Long runs must look different; in ours, consecutive vertices agree on many coordinates, and the regions around different jumps are disjoint.

\subsection{Further related work}

Hollanders~\cite[Ch.~5]{Hollanders15} showed that order-regular matrices of a special form are realizable by AUSOs: after complementing all entries, the even-indexed rows are supported on one fixed set of coordinates and the odd-indexed rows on its complement. Such matrices have at most $\sqrt2^{\,n+2}-1$ rows. For general USOs, Szabó and Welzl~\cite{SzaboWelzl01} gave a deterministic algorithm with $O(1.61^n)$ evaluations, the Fibonacci seesaw, and Schurr and Szabó~\cite{SchurrSzabo04} proved an almost quadratic lower bound for deterministic algorithms. For AUSOs, \textsc{RandomFacet} is subexponential~\cite{Gaertner02}, whereas \textsc{RandomEdge} can need $2^{\Omega(n^{1/3})}$ evaluations~\cite{MatousekSzabo06}; see~\cite{HPZ14} for upper bounds on \textsc{RandomEdge} and \textsc{RandomJump}. Policy iteration is strongly polynomial for MDPs and turn-based stochastic games with a fixed discount factor~\cite{Ye11,HMZ13}, but in general Howard's algorithm can take exponentially many iterations on parity games and MDPs~\cite{Friedmann09,Fearnley10}.

\paragraph{Organization.}
\Cref{sec:prelim} collects preliminaries: the counting argument behind the upper bound, and the surgery principle. \Cref{sec:gadget} constructs the gadget, and \cref{sec:chain} chains copies of it into one long run and proves \cref{thm:main}. \Cref{sec:discussion} discusses runs whose jump faces share a vertex, order-regular matrices, and the second-order term, and \cref{sec:conclusion} lists open problems.

\section{Preliminaries}\label{sec:prelim}

\subsection{Cubes and orientations}

We write $[n]=\{1,\dots,n\}$ and identify the vertices of $Q_n$ with the subsets of $[n]$. For a vertex $v$ we write $v_k=1$ if $k\in v$ and $v_k=0$ otherwise, and $\oplus$ denotes symmetric difference; two vertices are adjacent if they differ in one element. For $v,J\subseteq[n]$, the \emph{face} $F(v,J)=\{w: w\oplus v\subseteq J\}$ is the subcube through $v$ with \emph{free coordinates} $J$; its vertices agree with $v$ on the \emph{fixed} coordinates $[n]\setminus J$. Two faces are disjoint if and only if some coordinate is fixed in both of them, with different values. 

An orientation of $Q_n$ is given by its \emph{outmap} $s\colon2^{[n]}\to2^{[n]}$, where $k\in s(v)$ if the edge between $v$ and $v\oplus\{k\}$ is directed away from $v$; consistency means that $k\in s(v)$ if and only if $k\notin s(v\oplus\{k\})$. A convenient way to define an orientation is by \emph{targets}: if for every vertex $v$ and coordinate $k$ we prescribe a value $\beta_k(v)\in\{0,1\}$ that does not depend on $v_k$, then setting $k\in s(v)$ if and only if $v_k\neq\beta_k(v)$ defines an orientation, in which every edge in direction $k$ points towards its endpoint whose $k$th coordinate equals the target. A vertex $v$ of a face $F(w,J)$ is its \emph{sink} if $s(v)\cap J=\emptyset$, and its \emph{source} if $J\subseteq s(v)$. The orientation is a \emph{unique sink orientation} (USO) if every face has exactly one sink, and an \emph{acyclic USO} (AUSO) if, in addition, it has no directed cycle. Reversing all edges turns $s$ into the orientation $v\mapsto[n]\setminus s(v)$, and exchanges sinks and sources. We use the following facts.

\begin{enumerate}[label=(F\arabic*),ref=(F\arabic*),leftmargin=*]
  \item\label{F:SW} \cite{SzaboWelzl01} The outmap of a USO is a bijection.
  \item\label{F:reach} In an AUSO, write $u\preceq v$ if there is a directed path from $u$ to $v$, and $u\prec v$ if moreover $u\neq v$; this is a partial order. In every face $F$, the source of $F$ reaches every vertex of $F$, and every vertex of $F$ reaches the sink of $F$, along directed paths inside $F$. Indeed, if we follow outgoing edges inside $F$ from any vertex, acyclicity forces us to stop at a sink of $F$, which is unique; following edges backwards, we end at the source.
  \item\label{F:aut} The restriction of an AUSO to a face is an AUSO of that face. For every $z\subseteq[n]$, the outmap $v\mapsto s(v\oplus z)$ is again an AUSO, the image of $s$ under the automorphism $v\mapsto v\oplus z$ of $Q_n$.
  \item\label{F:tri} (Triangular orientations.) Let the coordinates be ordered as $k_1,\dots,k_n$, and let an orientation be defined by targets such that $\beta_{k_a}(v)$ depends only on $v_{k_1},\dots,v_{k_{a-1}}$, for every $a$. Then it is an AUSO. Indeed, the unique sink of a face is obtained by setting its free coordinates, in the order $k_1,k_2,\dots$, to their targets, and its unique source by setting them to the complements of their targets. Along a directed cycle, the first coordinate in this order that is flipped would have a constant target, so it could be flipped only once.
  \item\label{F:prod} (Products.) If $s_1$ and $s_2$ are orientations of two cubes with disjoint sets of coordinates, their \emph{product} is the orientation $(v_1,v_2)\mapsto s_1(v_1)\cup s_2(v_2)$ of the cube on the union of the coordinates. If $s_1,s_2$ are AUSOs, so is their product: a face of the product is a product of faces, and its sinks are the pairs of sinks; and a directed cycle of the product would project to a closed directed walk with at least one edge in one of the factors. Moreover, $(v_1,v_2)\preceq(w_1,w_2)$ holds if and only if $v_1\preceq w_1$ and $v_2\preceq w_2$.
\end{enumerate}

\paragraph{Intervals.}
In an AUSO, the \emph{interval} between vertices $u\preceq v$ is $[u,v]=\{z:u\preceq z\preceq v\}$. We call a set of vertices \emph{convex} if it contains every directed path between any two of its vertices. Intervals are convex: if $a\preceq z\preceq b$ with $a,b\in[u,v]$, then $u\preceq z\preceq v$. By~\ref{F:reach}, the whole cube is the interval between the global source and the global sink, and by~\ref{F:prod}, in a product of AUSOs the interval between $(u_1,u_2)$ and $(v_1,v_2)$ is $[u_1,v_1]\times[u_2,v_2]$.

\subsection{Runs}

Started at $x_0$, \BA produces the \emph{run} $x_0,x_1,\dots,x_M$ with $x_{i+1}=x_i\oplus s(x_i)$, where $x_M$ is the global sink. For $0\le i\le M$ we write
\[
  S_i=s(x_i),\qquad O_i=F(x_i,S_i),\qquad \bar O_i=F(x_i,[n]\setminus S_i).
\]
The \emph{jump face} $O_i$ is spanned by the outgoing edges at $x_i$ and has $x_i$ as its source; $\bar O_i$ is spanned by the incoming edges and has $x_i$ as its sink; and $x_{i+1}$ is the vertex of $O_i$ antipodal to $x_i$. Recall that $H(n)$ is the maximum of $M$ over all AUSOs of $Q_n$ and all starting vertices $x_0$. It is nondecreasing in $n$: if $s$ is an AUSO of $Q_n$, then $v\mapsto s(v\cap[n])\cup(v\cap\{n+1\})$ is an AUSO of $Q_{n+1}$ in which all edges in direction $n+1$ point to the facet of sets not containing $n+1$, and runs in that facet are unchanged.

\begin{lemma}[\cite{Hansen12,GHDJ17}]\label{lem:chain}
  For every run, \textup{(i)} $x_0\prec x_1\prec\dots\prec x_M$, and \textup{(ii)} $\bar O_i\cap O_j=\emptyset$ for all $0\le i<j\le M$.
\end{lemma}

\begin{proof}
  (i) We have $x_{i+1}\in O_i$, and $x_i$ is the source of $O_i$, so $x_i\preceq x_{i+1}$ by~\ref{F:reach}; moreover $x_i\neq x_{i+1}$ for $i<M$. (ii) If $z\in\bar O_i\cap O_j$, then $z\preceq x_i$ and $x_j\preceq z$ by~\ref{F:reach}, so $x_j\preceq x_i$, contradicting~(i).
\end{proof}

By (i), the vertices of a run are distinct, so $H(n)\le2^n-1$. A refinement of this argument gives the known upper bound and, more importantly for us, describes the shape of long runs. For $0\le i<M$ let $k_i=|S_i\setminus S_{i+1}|$ and $k'_i=|S_i\cap S_{i+1}|$.

\begin{lemma}\label{lem:packing}
  For every run on an AUSO of $Q_n$,
  \[
    \sum_{i=0}^{M-1}\bigl(2^{k_i}-1+k'_i\bigr)\ \le\ 2^n-1.
  \]
\end{lemma}

\begin{proof}
  Let $[x_i,x_{i+1})=\{z: x_i\preceq z\prec x_{i+1}\}$. These sets are pairwise disjoint for $i<M$: if $z$ lies in $[x_i,x_{i+1})$ and in $[x_j,x_{j+1})$ for some $i<j$, then $x_j\preceq z\prec x_{i+1}\preceq x_j$ by \cref{lem:chain}(i). None of them contains the sink $x_M$. So it suffices to show that $|[x_i,x_{i+1})|\ge2^{k_i}-1+k'_i$.

  The faces $O_i$ and $\bar O_{i+1}$ both contain $x_{i+1}$, so $C=O_i\cap\bar O_{i+1}=F(x_{i+1},S_i\setminus S_{i+1})$ is a face of dimension $k_i$. Every $z\in C$ satisfies $x_i\preceq z$, as $x_i$ is the source of $O_i$, and $z\preceq x_{i+1}$, as $x_{i+1}$ is the sink of $\bar O_{i+1}$. So the $2^{k_i}-1$ vertices of $C\setminus\{x_{i+1}\}$ lie in $[x_i,x_{i+1})$. Next, let $z^*=x_i\oplus(S_i\cap S_{i+1})$. Since $z^*\oplus x_{i+1}=S_i\setminus S_{i+1}$, we have $z^*\in C$. The face $E=F(x_i,S_i\cap S_{i+1})\subseteq O_i$ has source $x_i$ and contains $z^*$, so $E$ contains a directed path from $x_i$ to $z^*$. This path has at least $|x_i\oplus z^*|=k'_i$ edges, so at least $k'_i$ of its vertices are different from $z^*$; they lie in $[x_i,x_{i+1})$. They do not lie in $C$, because $E\cap C=\{z^*\}$: a vertex of $E\cap C$ agrees with $x_i$ outside $S_i\cap S_{i+1}$ and with $x_{i+1}$ outside $S_i\setminus S_{i+1}$, and $x_i,x_{i+1}$ agree outside $S_i$. Hence $|[x_i,x_{i+1})|\ge2^{k_i}-1+k'_i$.
\end{proof}

\begin{corollary}[cf.~\cite{MansourSingh99,HGDJ16}]\label{cor:upper}
  $H(n)\le(2+o(1))\,2^n/n$.
\end{corollary}

\begin{proof}
  Since $2^k-1\ge k$, \cref{lem:packing} gives $\sum_{i<M}|S_i|\le2^n-1$. The vertices $x_0,\dots,x_{M-1}$ are distinct and $s$ is a bijection by~\ref{F:SW}, so for every $j$ at most $\binom nj$ indices $i$ have $|S_i|=j$. Let $\eta=\sqrt{n\ln n}$ and $k_0=\lceil n/2-\eta\rceil$. By Hoeffding's inequality, at most $\sum_{j<k_0}\binom nj\le2^ne^{-2\eta^2/n}=2^n/n^2$ indices have $|S_i|<k_0$, and at most $(2^n-1)/k_0$ indices have $|S_i|\ge k_0$. Hence $M\le2^n/n^2+2^n/(n/2-\eta)=(2+o(1))2^n/n$.
\end{proof}

\begin{remark}[The shape of long runs]\label{rem:shape}
  Let $\bar k=\frac1M\sum_{i<M}k_i$. By convexity, \cref{lem:packing} gives $M(2^{\bar k}-1)\le2^n-1$, so a run with $2^{n-o(n)}$ jumps has $\bar k=o(n)$. Now $x_i\oplus x_{i+2}=S_i\oplus S_{i+1}$, and
  \[
    \sum_{i\le M-2}|S_i\oplus S_{i+1}|=\sum_{i\le M-2}\bigl(k_i+|S_{i+1}\setminus S_i|\bigr)=2\sum_{i\le M-2}k_i+|S_{M-1}|-|S_0|,
  \]
  so in such a run the vertices $x_i$ and $x_{i+2}$ are at average Hamming distance $o(n)$. On the other hand, by the counting in the proof of \cref{cor:upper}, at most $2^{(1-c_\eps)n}$ jumps have $|S_i|\le(\frac12-\eps)n$, for some $c_\eps>0$. So in a run with $2^{n-o(n)}$ jumps, most steps flip almost half of the coordinates, while the even-indexed vertices and the odd-indexed vertices each drift slowly.
\end{remark}

\subsection{Bijective outmaps and local surgery}

The following characterization is simple, but it is the key to all our reorientations.

\begin{lemma}\label{lem:bijective}
  For an acyclic orientation $s$ of $Q_n$, the following are equivalent: \textup{(i)} $s$ is a USO; \textup{(ii)} every face has exactly one source; \textup{(iii)} $s$ is a bijection.
\end{lemma}

\begin{proof}
  A vertex $v$ is the sink of the face $F(v,J)$ if and only if $J\cap s(v)=\emptyset$, so it is the sink of exactly $2^{n-|s(v)|}$ faces. If $s$ is a bijection, the number of pairs $(F,v)$ such that $v$ is a sink of the face $F$ is therefore $\sum_{T\subseteq[n]}2^{n-|T|}=3^n$, which is the number of faces. Since $s$ is acyclic, every face has at least one sink, so every face has exactly one. Thus (iii) implies (i), and (i) implies (iii) by~\ref{F:SW}. The reversed orientation $v\mapsto[n]\setminus s(v)$ is acyclic, its sinks are the sources of $s$, and it is a bijection if and only if $s$ is; so applying the equivalence of (i) and (iii) to it shows that (ii) and (iii) are equivalent.
\end{proof}

\begin{lemma}[Local surgery]\label{lem:surgery}
  Let $s_0$ be an AUSO of $Q_n$, and let $V_1,\dots,V_k$ be pairwise disjoint sets of vertices such that
  \begin{enumerate}[label=(\alph*),ref=(\alph*)]
    \item\label{surg:convex} each $V_a$ is convex with respect to $s_0$, and
    \item\label{surg:order} every directed path of $s_0$ that starts in $V_a$ and ends in $V_{a'}$ with $a\neq a'$ satisfies $a<a'$.
  \end{enumerate}
  Let $s$ be obtained from $s_0$ by reorienting some edges whose two endpoints lie in the same set $V_a$, in such a way that, for every $a$, the edges with both endpoints in $V_a$ form an acyclic orientation, and the multisets $\{s(v):v\in V_a\}$ and $\{s_0(v):v\in V_a\}$ are equal. Then $s$ is an AUSO.
\end{lemma}

\begin{proof}
  The outmaps change only on $V_1\cup\dots\cup V_k$, and on each $V_a$ they are permuted. Since $s_0$ is a bijection by~\ref{F:SW}, so is $s$, and by \cref{lem:bijective} it suffices to show that $s$ is acyclic. Call an edge \emph{internal} if both of its endpoints lie in the same set $V_a$; all other edges have the same orientation in $s$ and $s_0$. Let $Z$ be a directed cycle of $s$. It is not a cycle of $s_0$, so it has an internal edge; and it does not consist of internal edges of a single $V_a$, since these are oriented acyclically. Decompose $Z$ into \emph{visits}, i.e., maximal subpaths whose vertices all lie in one set $V_a$. Between two consecutive visits, $Z$ follows a nonempty path of non-internal edges, which is a directed path of $s_0$. Such a path leaves the set of the visit before it, so by~\ref{surg:convex} it ends in a different set, and by~\ref{surg:order} the index of that set is larger. (If $Z$ has a single visit, the path from its end back to its start leaves and re-enters one set, contradicting~\ref{surg:convex}.) Going around $Z$, the indices of the visited sets would increase strictly, which is absurd.
\end{proof}

\begin{remark}\label{rem:hypersink}
  The lemma of Schurr and Szabó~\cite[Lemma~2]{SchurrSzabo05} is the special case in which $k=1$, the set $V_1$ is a face all of whose boundary edges point into it, and the orientation inside $V_1$ is replaced by an arbitrary AUSO of the face. Such a face is convex, since no directed path leaves it, and before and after the replacement its vertices have every subset of the free coordinates as the free part of their outmap exactly once.
\end{remark}

\section{A cube with many reversible pairs}\label{sec:gadget}

In this section we construct the gadget with the properties~\ref{P:jump}--\ref{P:reverse} of the introduction. Throughout, $m,d\ge2$ are integers.

\subsection{Arrays}

An \emph{array} is a sequence $u=(u_0,u_1,\dots,u_d)$ of subsets of $[m]$ with $u_0=u_d=\emptyset$. We think of $u_i$ as the $i$th column of a binary matrix whose rows are indexed by $[m]$; so there are $2^{m(d-1)}$ arrays. For $h\in[d]$, the set
\[
  \Delta_h(u)=u_{h-1}\oplus u_h\ \subseteq[m]
\]
consists of the rows in which the array changes between columns $h-1$ and $h$, and $c(u)=(|\Delta_1(u)|,\dots,|\Delta_d(u)|)$ is the \emph{change vector} of $u$.

\begin{lemma}\label{lem:class}
  Some change vector is shared by at least $2^{m(d-1)}/(m+1)^d$ arrays.
\end{lemma}

\begin{proof}
  There are $2^{m(d-1)}$ arrays and at most $(m+1)^d$ change vectors.
\end{proof}

From now on we fix a vector $c=(c_1,\dots,c_d)$, let $\cW$ be the set of arrays with change vector $c$, and assume that $K=|\cW|\ge2$. We write $C_i=c_i+c_{i+1}+\dots+c_d$ for $i\in[d]$, and $C_{d+1}=0$.

\subsection{The cube and the selected vertices}

The gadget lives in a cube with $b=(m+1)d$ coordinates: $d$ \emph{control coordinates} $\tau_1,\dots,\tau_d$, and $md$ \emph{data coordinates} $(r,i)$ with $r\in[m]$ and $i\in[d]$. We write a vertex as $(t;z)=(t;z_1,\dots,z_d)$, where $t=(t_1,\dots,t_d)\in\{0,1\}^d$ lists the values of the control coordinates and the \emph{column} $z_i\subseteq[m]$ is the set of rows $r$ in which the vertex has value $1$ at $(r,i)$. We always put $z_0=z_{d+1}=\emptyset$. Let
\[
  p_j=(\underbrace{1,\dots,1}_{j},\underbrace{0,\dots,0}_{d-j})\qquad(0\le j\le d).
\]
The vertices $(p_j;z)$ form \emph{layer} $j$; the vertices in the layers $0,\dots,d$ are \emph{path vertices}, and all other vertices are \emph{off-path}. For $u\in\cW$, the \emph{selected vertices} are
\[
  A_u=(p_0;\,u_0,u_1,\dots,u_{d-1})\qquad\text{and}\qquad B_u=(p_d;\,u_1,u_2,\dots,u_d).
\]
So the data part of $A_u$ is the array without its last column, and that of $B_u$ is the array without its first column. The two vertices differ in all control coordinates and in the data coordinates $(r,i)$ with $r\in\Delta_i(u)$; we denote this set of $d+C_1$ coordinates by $D_u$, so that $A_u\oplus B_u=D_u$. Distinct arrays give distinct selected vertices.

\subsection{The orientation}

For $z=(z_1,\dots,z_d)$ and $0\le k\le d$, let $\delta_k(z)=|z_k\oplus z_{k+1}|$ be the number of rows in which columns $k$ and $k+1$ disagree, and for $0\le i\le d$ let
\[
  R_i(z)=\sum_{k=i}^{d}\delta_k(z)
\]
be the number of disagreements at or to the right of column $i$. For $h\in[d]$, we say that $z$ \emph{passes the test $G_h$} if
\[
  R_i(z)\ \ge\ C_i\qquad\text{for all $i$ with $h<i\le d$}.
\]
Every $z$ passes $G_d$, and if $z$ passes $G_h$, it also passes $G_{h+1}$. We define the orientation $s$ of the gadget by the following targets.

\begin{itemize}[leftmargin=*]
  \item \emph{Control coordinate $\tau_h$ at $(t;z)$.} If $t_k=1$ for all $k<h$ and $t_k=0$ for all $k>h$, then the edge in direction $\tau_h$ joins $(p_{h-1};z)$ and $(p_h;z)$, and we call it a \emph{path edge}. Its target is $1$ if $z$ passes $G_h$, and $0$ otherwise; that is, the path edge points forward, from layer $h-1$ to layer $h$, if and only if $z$ passes $G_h$. For all other edges in direction $\tau_h$, the target is $1$ if $t_k=0$ for all $k>h$, and $0$ otherwise; we call this the \emph{default rule}.
  \item \emph{Data coordinate $(r,i)$ at $(t;z)$.} If $(t;z)$ lies in layer $j$, the target is the value of row $r$ in column $i-1$ if $i\le j$, and in column $i+1$ if $i>j$: columns $1,\dots,j$ \emph{copy from the left}, and columns $j+1,\dots,d$ \emph{copy from the right} (\cref{fig:copy}). At off-path vertices the target is $0$.
\end{itemize}

\begin{figure}[t]
  \centering
  \includegraphics{copy-rule.pdf}
  \caption{(a) The control path of the gadget for $d=6$; the path edge $\tau_h$ between layers $h-1$ and $h$ points forward if and only if the columns pass the test $G_h$. (b) The copy rule in layer $j=3$: each data bit is directed towards the value of the same row in the column from which its arrow comes. The boundary columns $z_0=z_7=\emptyset$ are fixed.}
  \label{fig:copy}
\end{figure}

A data flip at a path vertex makes a bit agree with the neighbouring column that it copies. Copying from the right therefore moves disagreements to the left, and the counts $R_i$ record how many disagreements are left to the right of column $i$. The test $G_h$ lets the control path advance past $\tau_h$ only while none of these counts with $i>h$ has dropped below its value at the vertices $A_v$, which we compute now.

\begin{observation}\label{obs:selected}
  Let $v\in\cW$. Then $R_i(A_v)=C_i$ and $R_i(B_v)=C_{i+1}$ for all $i\in[d]$, and $R_0(A_v)=R_0(B_v)=C_1$, where we apply $R_i$ to the columns of a vertex. Moreover, $s(A_v)=D_v$.
\end{observation}

\begin{proof}
  The columns of $A_v$ are $z_k=v_{k-1}$ for $1\le k\le d+1$, as $v_d=\emptyset$, and $z_0=\emptyset$; so $\delta_0=|v_0|=0$ and $\delta_k=|v_{k-1}\oplus v_k|=c_k$ for $k\in[d]$. The columns of $B_v$ are $z_k=v_k$ for $0\le k\le d$, and $z_{d+1}=\emptyset$; so $\delta_k=c_{k+1}$ for $0\le k<d$ and $\delta_d=0$. This gives the values of $R_i$. In layer $0$ every column copies from the right, so the data coordinates leaving $A_v$ are the $(r,i)$ with $r\in z_i\oplus z_{i+1}=\Delta_i(v)$. The path edge $\tau_1$ leaves $A_v$, since $A_v$ passes $G_1$, and so does every $\tau_h$ with $h\ge2$, by the default rule. Hence $s(A_v)=D_v$.
\end{proof}

\subsection{The gadget is an AUSO}

\begin{lemma}\label{lem:gadgetAUSO}
  The orientation $s$ is an AUSO.
\end{lemma}

\begin{proof}
  We first collect three properties.

  \emph{(a) The default rule.} On its own, the default rule defines an orientation of the cube $\{0,1\}^d$ of control values, in which the target of $\tau_h$ depends only on $t_{h+1},\dots,t_d$; by~\ref{F:tri}, with the order $\tau_d,\dots,\tau_1$, it is an AUSO. In it, $p_0\to p_1\to\dots\to p_d$ is a directed path, and at $p_j$ every edge in a direction $\tau_h$ with $h\notin\{j,j+1\}$ leaves $p_j$: for $h<j$ the target is $0$ but $t_h=1$, and for $h>j+1$ the target is $1$ but $t_h=0$. These edges lead to off-path vertices, and the tests change only path edges. Consequently,
  \begin{equation}\label{eq:noentry}
    \text{no edge is directed from an off-path vertex to a path vertex.}
  \end{equation}

  \emph{(b) Layers.} Within layer $j$, the target of $(r,i)$ depends only on the value at $(r,i-1)$ if $i\le j$, and only on the value at $(r,i+1)$ if $i>j$, where the values at $(r,0)$ and $(r,d+1)$ are constant $0$. Using, for each row $r$, the order $(r,1),\dots,(r,j),(r,d),(r,d-1),\dots,(r,j+1)$, we see from~\ref{F:tri} that every layer is oriented as an AUSO of the data cube. The off-path vertices carry the product of the default rule and of the orientation of the data cube towards $\emptyset$, which is acyclic by~\ref{F:prod}.

  \emph{(c) Disagreements only move left.} Let $j<i\le d$, and consider a data edge inside layer $j$, directed from $(p_j;z)$ to $(p_j;z')$. Then $R_i(z')\le R_i(z)$. Indeed, let $(r,k)$ be its direction. If $k<i$, then $R_i$ does not change. If $k\ge i$, then $k>j$, so column $k$ copies from the right: the flip makes row $r$ of column $k$ agree with column $k+1$, which decreases $\delta_k$ by one, and it changes $\delta_{k-1}$ by $\pm1$, which counts towards $R_i$ only if $k>i$. In both cases $R_i$ does not increase.

  \emph{Acyclicity.} By~\eqref{eq:noentry}, a directed cycle consists of path vertices only or of off-path vertices only, and the latter is impossible by~(b). Suppose that a directed cycle of path vertices crosses some path edge $\tau_h$. Then it also crosses it backward, from $(p_h;z)$ to $(p_{h-1};z)$, where $z$ fails $G_h$, so $R_i(z)<C_i$ for some $i>h$. Afterwards the cycle stays in the layers $0,\dots,h-1$ until it crosses $\tau_h$ forward again. Along the way $R_i$ does not increase, by~(c), so the test $G_h$ still fails when the cycle is back in layer $h-1$, and the forward crossing is impossible. Hence the cycle lies in a single layer, which is impossible by~(b).

  \emph{Unique sources.} Let $\Phi$ be a face of the gadget cube; it is the product of a face $\Phi_c$ of the cube of control values and a face $\Phi_d$ of the data cube. If $\Phi_c$ contains no $p_j$, then $\Phi$ is oriented as a face of the product in~(b), and it has a unique source. Otherwise, the indices $j$ with $p_j\in\Phi_c$ form an interval $\{j_0,\dots,j_1\}$, because a control coordinate $\tau_h$ that is fixed in $\Phi_c$ forces $j\ge h$ if its value is $1$ and $j<h$ if its value is $0$. Under the default rule, $p_{j_0}$ is the source of $\Phi_c$: all control edges at $p_{j_0}$ leave it except $\tau_{j_0}$, which is fixed in $\Phi_c$ because $p_{j_0-1}\notin\Phi_c$. As the default rule is a USO, every other vertex of $\Phi_c$ has an incoming edge in $\Phi_c$ under the default rule. So every off-path vertex of $\Phi$ has an incoming control edge in $\Phi$, which is not a path edge and is therefore also incoming under $s$. Hence a source of $\Phi$ is a path vertex $(p_j;\zeta_j)$ with $j_0\le j\le j_1$, where $\zeta_j$ denotes the unique source of $\Phi_d$ in the orientation of layer $j$; and $(p_j;\zeta_j)$ is a source of $\Phi$ if and only if
  \[
    \bigl(j=j_0\ \text{ or }\ \zeta_j\text{ fails }G_j\bigr)\qquad\text{and}\qquad\bigl(j=j_1\ \text{ or }\ \zeta_j\text{ passes }G_{j+1}\bigr).
  \]
  For $j_0<h\le j_1$, the sources $\zeta_{h-1}$ and $\zeta_h$ agree in the columns $h+1,\dots,d$: in both layers these columns copy from the right, so the free bits of the source in these columns are determined from right to left by the same rule (each differs from the bit to its right), and the fixed bits are those of $\Phi_d$. Since the test $G_h$ depends only on the columns $h+1,\dots,d$, it has the same outcome $g_h\in\{\text{pass},\text{fail}\}$ at $\zeta_{h-1}$ and at $\zeta_h$. If $g_h=\text{pass}$, then $\zeta_h$ passes $G_h$ and hence $G_{h+1}$, so $g_{h+1}=\text{pass}$. Thus $g_{j_0+1},\dots,g_{j_1}$ consists of fails followed by passes, and exactly one index $j$ satisfies the condition above, namely $j_0$ plus the number of fails. So $\Phi$ has a unique source, and $s$ is an AUSO by \cref{lem:bijective}.
\end{proof}

\subsection{Paths from \texorpdfstring{$A_u$}{A\_u}}

Fix $u\in\cW$. For $h\in[d]$ and $X\subseteq\Delta_h(u)$, let
\[
  q_h(X)=\bigl(p_{h-1};\,u_1,\dots,u_{h-1},\ u_{h-1}\oplus X,\ u_h,\dots,u_{d-1}\bigr),
\]
the vertex of layer $h-1$ whose columns before column $h$ are already shifted, whose column $h$ is $u_{h-1}$ with the rows in $X$ flipped, and whose columns after column $h$ are not yet shifted. Let $\cQ_h=\{q_h(X):X\subseteq\Delta_h(u)\}$, a face of dimension $c_h$. Note that $q_1(\emptyset)=A_u$, that for $h<d$ the vertices $q_h(\Delta_h(u))$ and $q_{h+1}(\emptyset)$ have the same columns $(u_1,\dots,u_h,u_h,\dots,u_{d-1})$, and that $q_d(\Delta_d(u))$ has the same columns as $B_u$.

\begin{lemma}\label{lem:paths}
  Let $u\in\cW$.
  \begin{enumerate}[label=(\alph*),ref=(\alph*)]
    \item\label{paths:a} If $A_u\preceq A_v$ or $A_u\preceq B_v$ for some $v\in\cW$, then $v=u$.
    \item\label{paths:b} The interval $I_u=[A_u,B_u]$ is $\cQ_1\cup\dots\cup\cQ_d\cup\{B_u\}$; in particular, $|I_u|=1+\sum_h2^{c_h}$.
    \item\label{paths:c} The edges with both endpoints in $I_u$ are the edges of the faces $\cQ_h$, directed from $q_h(X)$ to $q_h(X\cup\{r\})$, and the $d$ path edges from $q_h(\Delta_h(u))$ to $q_{h+1}(\emptyset)$ for $h<d$ and from $q_d(\Delta_d(u))$ to $B_u$, in the directions $\tau_1,\dots,\tau_d$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let $W$ be a directed path from $A_u$ to a selected vertex $y$. Since $A_u$ and $y$ are path vertices, \eqref{eq:noentry} shows that all vertices of $W$ are path vertices; so every edge of $W$ is a data edge inside a layer or a path edge.

  \emph{The case $y=A_v$.} If $W$ stays in layer $0$, all of its data flips copy from the right. A flip in column $k$ then decreases $\delta_k$ by one and changes only $\delta_{k-1}$ besides, so it decreases $R_k$ by one; and no $R_i$ with $i\in[d]$ ever increases, by property~(c) in the proof of \cref{lem:gadgetAUSO}. Since $R_i(A_u)=C_i=R_i(A_v)$ for all $i\in[d]$ by \cref{obs:selected}, $W$ has no edges, and $v=u$. If $W$ leaves layer $0$, it returns for the last time through a path edge $\tau_1$ directed backward, at columns $z$ that fail $G_1$; so $R_i(z)<C_i$ for some $i\ge2$. As $R_i$ does not increase in layer $0$ afterwards, $R_i(A_v)<C_i$, a contradiction.

  \emph{The case $y=B_v$: the control path.} After crossing a path edge $\tau_h$ backward, $W$ can never cross it forward again, by the argument for acyclicity in the proof of \cref{lem:gadgetAUSO}. Since $W$ ends in layer $d$, it never crosses a path edge backward. So it crosses $\tau_1,\dots,\tau_d$ forward, once each and in this order, and it is in layer $j$ between its crossings of $\tau_j$ and $\tau_{j+1}$.

  \emph{Every flip moves a disagreement.} A data flip in column $k$ makes the flipped bit agree with the neighbouring column that it copies, and it toggles its agreement with the other neighbouring column. So it changes $R_0$ by $0$ or by $-2$. Since $R_0(A_u)=R_0(B_v)=C_1$ by \cref{obs:selected}, every flip of $W$ leaves $R_0$ unchanged: it moves a disagreement of its row from one side of column $k$ to the other. Hence, among $R_1,\dots,R_d$, a flip in column $k$ changes only $R_k$, by $-1$ if it copies from the right and by $+1$ if it copies from the left.

  \emph{Every column is shifted in its own layer.} Fix $h\in[d]$. Before $W$ crosses $\tau_h$, it is in layers below $h$, where every column $i>h$ copies from the right; so each flip in such a column decreases $R_i$, and nothing increases it. When $W$ crosses $\tau_h$, it passes $G_h$, so $R_i\ge C_i=R_i(A_u)$ for $i>h$; hence no column $i>h$ has been flipped before $W$ crosses $\tau_h$. In particular, column $h+1$ keeps its initial value $u_h$ until then (for $h=d$, the column $z_{d+1}=\emptyset=u_d$ never changes), and by the same argument for $h-1$, column $h$ keeps its initial value $u_{h-1}$ until $W$ crosses $\tau_{h-1}$. Between these two crossings, $W$ is in layer $h-1$, where column $h$ copies from column $h+1$, whose value is $u_h$. So each row of column $h$ flips at most once there, only rows in $u_{h-1}\oplus u_h=\Delta_h(u)$ can flip, and each such flip decreases $R_h$ by one. After $W$ has crossed $\tau_h$, every flip in column $h$ copies from the left and increases $R_h$ by one. As $R_h(A_u)-R_h(B_v)=C_h-C_{h+1}=c_h=|\Delta_h(u)|$, column $h$ flips in exactly the rows of $\Delta_h(u)$, once each, while $W$ is in layer $h-1$, and never afterwards.

  Consequently, $W$ ends at the vertex with columns $(u_1,\dots,u_d)$ in layer $d$, so $B_v=B_u$ and $v=u$, which proves~\ref{paths:a}. Moreover, the vertices of $W$ in layer $h-1$ are $q_h(X)$ for an increasing sequence of sets $X$ from $\emptyset$ to $\Delta_h(u)$. Conversely, every such sequence, followed by the path edge $\tau_h$, is a directed path: at $q_h(X)$, row $r\in\Delta_h(u)\setminus X$ of column $h$ differs from column $h+1=u_h$, so the edge in direction $(r,h)$ leaves $q_h(X)$; and at $q_h(\Delta_h(u))$ the columns after $h$ are unchanged, so $R_i=C_i$ for all $i>h$, the test $G_h$ is passed, and $\tau_h$ points forward. This proves~\ref{paths:b}. For~\ref{paths:c}, note that vertices in layers $h-1$ and $h'-1$ are adjacent only if $|h-h'|\le1$, and that $q_h(X)$ and $q_{h+1}(X')$ have the same columns only if $X=\Delta_h(u)$ and $X'=\emptyset$, as one sees by comparing columns $h$ and $h+1$. Similarly, the only neighbour of $B_u$ in $I_u$ is $q_d(\Delta_d(u))$. The directions of these edges were determined above.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics{interval.pdf}
  \caption{The interval $I_u=[A_u,B_u]$ for $m=d=3$ and $u=(000,110,011,000)$, where a column is written as the bits of rows $1,2,3$, and a vertex is labelled by its columns $z_1|z_2|z_3$. Each column of $u$ changes in two rows, so each $\cQ_h$ is a square; the rightmost vertex of a square has the same columns as the vertex after it. Arrows show the orientation $s$; reversing all of them gives the orientation $s'$ of \cref{lem:reverse}.}
  \label{fig:interval}
\end{figure}

\subsection{Reversing an interval}

\begin{lemma}\label{lem:reverse}
  Let $u\in\cW$, and let $s'$ be obtained from $s$ by reversing all edges with both endpoints in $I_u$. Then $s'(B_u)=D_u$, and the multisets $\{s(v):v\in I_u\}$ and $\{s'(v):v\in I_u\}$ are equal. Moreover, $s'$ is an AUSO.
\end{lemma}

\begin{proof}
  We first compute $s$ on $I_u$. At $q_h(X)$, every column $i<h$ copies from the left; it equals $u_i$, and its left neighbour equals $u_{i-1}$. Every column $i>h$ copies from the right; it equals $u_{i-1}$, and its right neighbour equals $u_i$, also for $i=d$, as $z_{d+1}=\emptyset=u_d$. So the data coordinates leaving $q_h(X)$ outside column $h$ are those of $D_u$. Column $h$ copies from the right, from $u_h$, so the data coordinates leaving $q_h(X)$ in column $h$ are the $(r,h)$ with $r\in\Delta_h(u)\setminus X$. All control coordinates except $\tau_{h-1}$ and $\tau_h$ leave $q_h(X)$ by the default rule. The path edge $\tau_h$ leaves forward: the columns after column $h$ are not yet shifted, so $R_i=C_i$ for all $i>h$, and $G_h$ is passed. For $h\ge2$, the path edge $\tau_{h-1}$ leaves (backward) if and only if $q_h(X)$ fails $G_{h-1}$; since
  \[
    R_h=\bigl|(u_{h-1}\oplus X)\oplus u_h\bigr|+C_{h+1}=C_h-|X|,
  \]
  this happens if and only if $X\neq\emptyset$. At $B_u$, every column copies from the left, so the data coordinates leaving $B_u$ are those of $D_u$; the control coordinates $\tau_h$ with $h<d$ leave by the default rule, and $\tau_d$ does not leave, since $G_d$ always holds.

  Altogether, $s(v)\subseteq D_u$ for all $v\in I_u$, and the sets $D_u\setminus s(v)$ are given in the first row of the following table. Here $(X,h)$ denotes the set of data coordinates $(r,h)$ with $r\in X$.
  \begin{center}
    \begin{tabular}{@{}lll@{}}
      \toprule
       & $D_u\setminus s(q_h(X))$ & $D_u\setminus s(B_u)$\\
      \midrule
      before reversal & $(X,h)$, together with $\tau_{h-1}$ if $h\ge2$ and $X=\emptyset$ & $\{\tau_d\}$\\
      after reversal & $(\Delta_h(u)\setminus X,h)$, together with $\tau_h$ if $X=\Delta_h(u)$ & $\emptyset$\\
      \bottomrule
    \end{tabular}
  \end{center}
  By \cref{lem:paths}\ref{paths:c}, the reversal changes, at $q_h(X)$, exactly the data coordinates $(r,h)$ with $r\in\Delta_h(u)$, the coordinate $\tau_h$ if $X=\Delta_h(u)$, and the coordinate $\tau_{h-1}$ if $h\ge2$ and $X=\emptyset$; at $B_u$ it changes only $\tau_d$. This gives the second row of the table, and in particular $s'(B_u)=D_u$. In both rows, the sets that occur are $\emptyset$, the singletons $\{\tau_1\},\dots,\{\tau_d\}$, and, for every $h$, the sets $(E,h)$ with $\emptyset\neq E\subseteq\Delta_h(u)$, each exactly once. (Before the reversal, $\emptyset$ occurs at $q_1(\emptyset)=A_u$, $\{\tau_{h-1}\}$ at $q_h(\emptyset)$ and $\{\tau_d\}$ at $B_u$; afterwards, $\emptyset$ occurs at $B_u$ and $\{\tau_h\}$ at $q_h(\Delta_h(u))$.) Hence the multisets of outmaps agree. Finally, $I_u$ is convex and the reversed orientation inside $I_u$ is acyclic, so $s'$ is an AUSO by \cref{lem:surgery} with $k=1$.
\end{proof}

\begin{corollary}\label{cor:separate}
  For distinct $u,v\in\cW$, no vertex of $I_u$ reaches a vertex of $I_v$. In particular, the intervals $I_u$, $u\in\cW$, are pairwise disjoint.
\end{corollary}

\begin{proof}
  If $a\in I_u$ reaches $a'\in I_v$, then $A_u\preceq a\preceq a'\preceq B_v$, so $v=u$ by \cref{lem:paths}\ref{paths:a}.
\end{proof}

Together, \cref{obs:selected}, \cref{cor:separate} and \cref{lem:reverse} establish the properties~\ref{P:jump}--\ref{P:reverse}: the gadget is an AUSO of dimension $b=(m+1)d$ with $K\ge2^{m(d-1)}/(m+1)^d$ pairs, for a suitable choice of $c$.

\section{Chaining the gadgets}\label{sec:chain}

In this section we fix $m,d\ge2$, a change vector $c$ with $K=|\cW|\ge2$, and an integer $L\ge2$. We write $s_\cW$ for the orientation of the gadget of \cref{sec:gadget}. We regard $\cW$ as an alphabet of $K$ letters and consider words $w=(w(1),\dots,w(L))\in\cW^L$; $\dH$ denotes the Hamming distance between words.

\subsection{Gray order and tags}

\begin{lemma}\label{lem:gray}
  The $N=K^L$ words of $\cW^L$ can be listed as $w_0,\dots,w_{N-1}$ so that consecutive words differ in exactly one position.
\end{lemma}

\begin{proof}
  We use the reflected Gray code. Fix an order $a_1,\dots,a_K$ of $\cW$. For $L=1$, list the letters in this order. For $L\ge2$, take the list for $L-1$, and concatenate the $K$ lists obtained by putting $a_k$ in front of every word of that list, reversing the list for even $k$. Within each part, consecutive words differ in one position by induction. At the junction between the parts of $a_k$ and $a_{k+1}$, the two words end with the same word of length $L-1$, since one part is the reverse of the other, so they differ only in the first position.
\end{proof}

For $0\le i\le N-2$, let $g_i\in[L]$ be the position in which $w_i$ and $w_{i+1}$ differ. A greedy colouring gives a map $\chi$ from $\cW^L$ to $\{0,\dots,\Gamma-1\}$ such that any two distinct words at Hamming distance at most $3$ get different colours, where
\[
  \Gamma\ \le\ \sum_{q=0}^{3}\binom Lq(K-1)^q\ \le\ (LK)^3 .
\]
Since $w_0$ and $w_1$ get different colours, $\Gamma\ge2$; let $\ell=\lceil\log_2\Gamma\rceil$. The tags use two \emph{palettes} $\Pi_0$ and $\Pi_1$, disjoint sets of $2\ell$ coordinates each, $\Pi_\eps=\{\pi^\eps_{a,0},\pi^\eps_{a,1}:a\in[\ell]\}$. If $\gamma_1,\dots,\gamma_\ell$ are the binary digits of a colour $\gamma$, its \emph{code} in palette $\eps$ is
\[
  E_\eps(\gamma)=\{\pi^\eps_{1,\gamma_1},\dots,\pi^\eps_{\ell,\gamma_\ell}\}.
\]
All codes have size $\ell$, and $E_\eps(\gamma)\subseteq E_\eps(\gamma')$ only if $\gamma=\gamma'$. The \emph{tag} of index $i$ is $T_i=E_{i\bmod2}(\chi(w_i))$; so the tags of even and odd indices lie in different palettes.

\subsection{The orientation}

The cube $Q_n$ has $n=Lb+4\ell$ coordinates: $L$ \emph{blocks}, each a copy of the $b$ coordinates of the gadget, and the $4\ell$ tag coordinates $\Pi_0\cup\Pi_1$. We write its vertices as $y=(y^{(1)},\dots,y^{(L)};\theta)$, where $y^{(\lambda)}$ is a vertex of the gadget cube and $\theta\subseteq\Pi_0\cup\Pi_1$ is the \emph{tag part}.

\paragraph{The original orientation.} Let $s_0$ be the product of $L$ copies of $s_\cW$ and of the orientation of the tag cube in which every edge points towards the smaller set:
\[
  s_0(y)=s_\cW(y^{(1)})\cup\dots\cup s_\cW(y^{(L)})\cup\theta.
\]
It is an AUSO by~\ref{F:prod}, and along its directed paths the tag part can only shrink.

\paragraph{The intended run.} For $0\le i<N$, let $x_i$ be the vertex with tag part $T_i$ and with
\[
  x_i^{(\lambda)}=A_{w_i(\lambda)}\ \text{ for all $\lambda$ if $i$ is even},\qquad x_i^{(\lambda)}=B_{w_i(\lambda)}\ \text{ for all $\lambda$ if $i$ is odd}.
\]

\paragraph{Regions.} For $0\le i\le N-2$, let $J_i=J_i^{(1)}\times\dots\times J_i^{(L)}\times J_i^{\tagp}$, where
\[
  J_i^{(\lambda)}=\begin{cases}I_{w_i(\lambda)}&\text{if }\lambda\neq g_i,\\[2pt] \text{the whole gadget cube}&\text{if }\lambda=g_i,\end{cases}
  \qquad\qquad
  J_i^{\tagp}=\{T_i\cup Y: Y\subseteq T_{i+1}\}.
\]
Clearly $x_i\in J_i$.

\paragraph{The new orientation.} The orientation $s$ agrees with $s_0$ on every edge that does not have both endpoints in the same region. An edge with both endpoints in $J_i$ has its direction in one block or among the tag coordinates of $T_{i+1}$, and we orient it as follows:
\begin{itemize}
  \item in a block $\lambda\neq g_i$: as in $s_\cW$ if $i$ is even, and in the opposite direction if $i$ is odd;
  \item in block $g_i$: towards the endpoint that agrees with $x_{i+1}^{(g_i)}$ in the direction of the edge;
  \item in a tag direction: towards the larger set.
\end{itemize}
This is well defined, since the regions are pairwise disjoint (\cref{lem:regions}). \Cref{tab:run} shows a small example.

\begin{table}[t]
  \centering
  \begin{tabular}{@{}cccccccc@{}}
    \toprule
    $i$ & $w_i$ & $x_i^{(1)}$ & $x_i^{(2)}$ & tag part & $g_i$ & $J_i^{(1)}$ & $J_i^{(2)}$\\
    \midrule
    $0$ & $aa$ & $A_a$ & $A_a$ & $T_0$ & $2$ & $I_a$ & whole cube\\
    $1$ & $ab$ & $B_a$ & $B_b$ & $T_1$ & $1$ & whole cube & $I_b$, reversed\\
    $2$ & $bb$ & $A_b$ & $A_b$ & $T_2$ & $2$ & $I_b$ & whole cube\\
    $3$ & $ba$ & $B_b$ & $B_a$ & $T_3$ & & & \\
    \bottomrule
  \end{tabular}
  \caption{The construction for $L=2$ blocks and $\cW=\{a,b\}$. In step $0$, block $1$ jumps from $A_a$ to $B_a$ inside $I_a$, while block $2$, whose letter changes, jumps from $A_a$ to $B_b$ through the uniformly oriented gadget cube. In step $1$, block $2$ jumps back from $B_b$ to $A_b$ inside the reversed interval $I_b$, and block $1$ changes its letter. For example, $m=d=2$ and $c=(1,1)$ give $K=2$ and, with $L=2$, an AUSO of dimension $2\cdot6+8=20$.}
  \label{tab:run}
\end{table}

\subsection{Analysis}

\begin{lemma}\label{lem:regions}
  Let $0\le i,j\le N-2$. If some vertex of $J_i$ reaches some vertex of $J_j$ in $s_0$, then $j\in\{i,i+1\}$. Moreover, every region $J_i$ is an interval of $s_0$, and the regions are pairwise disjoint.
\end{lemma}

\begin{proof}
  Let $y\in J_i$ and $y'\in J_j$ with $y\preceq y'$ in $s_0$. By~\ref{F:prod}, $y^{(\lambda)}\preceq y'^{(\lambda)}$ in $s_\cW$ for every block $\lambda$. For $\lambda\notin\{g_i,g_j\}$ we have $y^{(\lambda)}\in I_{w_i(\lambda)}$ and $y'^{(\lambda)}\in I_{w_j(\lambda)}$, so $w_i(\lambda)=w_j(\lambda)$ by \cref{cor:separate}. Hence $\dH(w_i,w_j)\le2$ and $\dH(w_j,w_{i+1})\le3$. The tag part shrinks along directed paths of $s_0$, so
  \[
    T_j\ \subseteq\ \theta(y')\ \subseteq\ \theta(y)\ \subseteq\ T_i\cup T_{i+1}.
  \]
  If $j\equiv i\pmod2$, then $T_j$ and $T_i$ lie in the same palette and $T_{i+1}$ in the other, so $T_j\subseteq T_i$; since all codes have the same size, $T_j=T_i$, so $w_j$ and $w_i$ have the same colour, and as $\dH(w_i,w_j)\le3$, we get $w_j=w_i$ and $j=i$. If $j\not\equiv i\pmod2$, then in the same way $T_j=T_{i+1}$ and $\dH(w_j,w_{i+1})\le3$ give $j=i+1$.

  Every factor of $J_i$ is an interval of the corresponding factor of $s_0$: the sets $I_u$ by definition, the whole gadget cube by~\ref{F:reach}, and $J_i^{\tagp}=[T_i\cup T_{i+1},T_i]$ in the tag cube. So $J_i$ is an interval of $s_0$ by~\ref{F:prod}. Finally, a vertex in $J_i\cap J_j$ with $i\neq j$ would give $j\in\{i,i+1\}$ and $i\in\{j,j+1\}$, which is impossible.
\end{proof}

For $0\le i\le N-2$ and every block $\lambda$, let $s_{i,\lambda}$ be the orientation of the gadget cube obtained from $s_\cW$ by reorienting the edges inside $J_i^{(\lambda)}$ according to the rule for block $\lambda$. Thus $s_{i,\lambda}=s_\cW$ if $\lambda\neq g_i$ and $i$ is even; $s_{i,\lambda}$ is the orientation $s'$ of \cref{lem:reverse} for $u=w_i(\lambda)$ if $\lambda\neq g_i$ and $i$ is odd; and $s_{i,g_i}$ is the uniform orientation $v\mapsto v\oplus x_{i+1}^{(g_i)}$ of the gadget cube.

\begin{lemma}\label{lem:factor}
  Let $0\le i\le N-2$ and $y\in J_i$. Then
  \[
    s(y)=s_{i,1}(y^{(1)})\cup\dots\cup s_{i,L}(y^{(L)})\cup\bigl(T_i\cup(T_{i+1}\setminus\theta)\bigr),
  \]
  where $\theta$ is the tag part of $y$.
\end{lemma}

\begin{proof}
  By \cref{lem:regions}, $y$ lies in no region other than $J_i$, so every edge at $y$ is oriented by the rule of $J_i$ or by $s_0$. An edge at $y$ in a direction of block $\lambda$ joins $y$ to a vertex $y'$ that differs from $y$ only in block $\lambda$, and $y'\in J_i$ if and only if $y'^{(\lambda)}\in J_i^{(\lambda)}$. So the edge lies inside $J_i$ if and only if it lies inside $J_i^{(\lambda)}$ in block $\lambda$; in this case it is oriented by the rule for block $\lambda$, and otherwise by $s_0$, that is, by $s_\cW$ in block $\lambda$. In both cases it is oriented as in $s_{i,\lambda}$. Among the tag directions, those in $T_{i+1}$ stay inside $J_i^{\tagp}$ and point towards the larger set, so they leave $y$ if and only if they are not in $\theta$. The others leave $J_i$ and point towards the smaller set; they leave $y$ if and only if they lie in $\theta\setminus T_{i+1}=T_i$.
\end{proof}

\begin{lemma}\label{lem:newAUSO}
  The orientation $s$ is an AUSO.
\end{lemma}

\begin{proof}
  We apply \cref{lem:surgery} to $s_0$ and the regions $J_0,\dots,J_{N-2}$, in this order. They are pairwise disjoint and convex by \cref{lem:regions}, and a directed path of $s_0$ from $J_i$ to $J_j$ with $i\neq j$ has $j=i+1$, again by \cref{lem:regions}. Inside $J_i$, the orientation $s$ is the product of acyclic orientations of the factors: of $I_u$ under $s_\cW$ or its reverse, of the gadget cube under a uniform orientation, and of $J_i^{\tagp}$ under the uniform orientation towards $T_i\cup T_{i+1}$; so it is acyclic. It remains to compare the multisets of outmaps on $J_i$. By \cref{lem:factor}, the outmap under $s$ of a vertex of $J_i$ is the disjoint union of its factorwise outmaps under $s_{i,1},\dots,s_{i,L}$ and the tag rule, and the same holds for $s_0$ with $s_\cW$ in every block and $\theta\mapsto\theta$ on the tags. So it suffices to compare the factors. For $\lambda\neq g_i$, the multisets of outmaps on $I_{w_i(\lambda)}$ under $s_{i,\lambda}$ and $s_\cW$ agree, trivially if $i$ is even and by \cref{lem:reverse} if $i$ is odd. For $\lambda=g_i$, both $s_{i,\lambda}$ and $s_\cW$ are bijections on the whole gadget cube, by~\ref{F:SW}. On the tags, $T_i\cup Y\mapsto T_i\cup(T_{i+1}\setminus Y)$ permutes $J_i^{\tagp}$, which is the set of original tag outmaps on $J_i^{\tagp}$. Hence $s$ is an AUSO by \cref{lem:surgery}.
\end{proof}

\begin{lemma}\label{lem:run}
  For $0\le i\le N-2$ we have $s(x_i)=x_i\oplus x_{i+1}$. Hence the run of \BA on $s$ started at $x_0$ begins with $x_0,x_1,\dots,x_{N-1}$.
\end{lemma}

\begin{proof}
  We use \cref{lem:factor} with $y=x_i$. Let $\lambda\neq g_i$ and $u=w_i(\lambda)=w_{i+1}(\lambda)$. If $i$ is even, then $s_{i,\lambda}(A_u)=s_\cW(A_u)=D_u$ by \cref{obs:selected}; if $i$ is odd, then $s_{i,\lambda}(B_u)=D_u$ by \cref{lem:reverse}. In both cases this equals $x_i^{(\lambda)}\oplus x_{i+1}^{(\lambda)}$, since $A_u\oplus B_u=D_u$. In block $g_i$ we have $s_{i,g_i}(x_i^{(g_i)})=x_i^{(g_i)}\oplus x_{i+1}^{(g_i)}$. On the tags we get $T_i\cup T_{i+1}=T_i\oplus T_{i+1}$, as the two tags lie in different palettes.
\end{proof}

\begin{theorem}\label{thm:chain}
  Let $m,d,L\ge2$, and let $c$ be a change vector shared by $K\ge2$ arrays. Then
  \[
    H\bigl((m+1)dL+4\ell\bigr)\ \ge\ K^L-1,\qquad\text{where }\ \ell=\lceil\log_2\Gamma\rceil\le3\log_2(LK)+1.
  \]
\end{theorem}

\begin{proof}
  By \cref{lem:newAUSO,lem:run}, the run of \BA on the AUSO $s$ started at $x_0$ makes at least $N-1=K^L-1$ jumps.
\end{proof}

\begin{remark}\label{rem:computer}
  We have also checked the construction by computer for small parameters. For all $m,d\ge2$ with $(m+1)d\le15$, and for every array of every change vector, the gadget is an AUSO, $s(A_u)=D_u$, the only selected vertex other than $A_u$ that $A_u$ reaches is $B_u$, $|I_u|=1+\sum_h2^{c_h}$, and the conclusions of \cref{lem:reverse} hold. Moreover, the complete orientations of \cref{thm:chain} for $m=d=L=2$, $c=(1,1)$ (dimension $20$) and for $m=2$, $d=3$, $L=2$, $c=(1,0,1)$ (dimension $26$) are AUSOs, and \BA follows the intended run on them.
\end{remark}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}

The upper bound is \cref{cor:upper}. For the lower bound, all logarithms are to base $2$. Let $t\ge2$ be an integer, choose $d=L=t$ and $m=\lceil t\log t\rceil$, and let $c$ be a change vector shared by the largest number $K$ of arrays. By \cref{lem:class}, $2^{m(t-1)}/(m+1)^t\le K\le2^{m(t-1)}$. By \cref{thm:chain}, $H(n_t)\ge K^t-1$ for
\[
  n_t=t^2(m+1)+4\ell,\qquad\text{where}\quad\ell\le3\log(tK)+1\le3mt+3\log t+1 .
\]
Since $t\log t\le m\le t\log t+1$, this gives
\[
  t^3\log t\ \le\ n_t\ \le\ t^3\log t+O(t^2\log t).
\]
On the other hand, for large $t$,
\[
  \log H(n_t)\ \ge\ t\log K-1\ \ge\ t\bigl(m(t-1)-t\log(m+1)\bigr)-1\ \ge\ t^3\log t-O(t^2\log t)\ \ge\ n_t-O(t^2\log t).
\]
Now let $n$ be large, and let $t$ be the largest integer with $n_t\le n$. Then $n<n_{t+1}$, and the bounds on $n_t$ and $n_{t+1}$ give $n_{t+1}-n_t=O(t^2\log t)$. As $H$ is nondecreasing,
\[
  \log H(n)\ \ge\ \log H(n_t)\ \ge\ n_t-O(t^2\log t)\ \ge\ n-O(t^2\log t).
\]
Finally, $t^3\log t\le n_t\le n$ gives $t^2\log t=(t^3\log t)^{2/3}(\log t)^{1/3}\le n^{2/3}(\log n)^{1/3}$, which proves $H(n)\ge2^{\,n-O(n^{2/3}(\log n)^{1/3})}$. \qed

\section{Discussion}\label{sec:discussion}

\subsection{Centred runs}\label{sec:centred}

The runs of \cref{thm:chain} have the shape described in \cref{rem:shape}: the vertices $x_i$ and $x_{i+2}$ differ only in the blocks $g_i$ and $g_{i+1}$ and in the tags, while every step flips $|D_u|=d+C_1$ coordinates in each unchanged block, about half of them for typical change vectors, with $c_h\approx m/2$. They differ from earlier constructions in another respect. We call a run \emph{centred} if its jump faces $O_0,\dots,O_{M-1}$ have a common vertex. The runs realized by Hollanders~\cite[Ch.~5]{Hollanders15} are centred. The following bound shows that centred runs cannot go beyond the golden ratio.

\begin{proposition}\label{prop:centred}
  A centred run on an AUSO of $Q_n$ makes at most $2F_{n+1}$ jumps.
\end{proposition}

\begin{proof}
  By~\ref{F:aut} we may assume that $\emptyset\in O_j$ for all $j<M$. Since $\emptyset\in F(x_j,S_j)$ means $x_j\subseteq S_j$, and $x_{j+1}=x_j\oplus S_j$, we get $x_j\cap x_{j+1}=\emptyset$ and $S_j=U_j:=x_j\cup x_{j+1}$. So $O_j$ consists of all subsets of $U_j$, and $\bar O_i=\{z:z\cap U_i=x_i\}$. For $i<j<M$, \cref{lem:chain}(ii) gives $\bar O_i\cap O_j=\emptyset$; as $x_i\in\bar O_i$, this means $x_i\not\subseteq U_j$.

  Group the vertices into the $h=\lfloor(M+1)/2\rfloor$ pairs $(x_{2t},x_{2t+1})$ with $0\le t<h$. Let $X_t$ be the smaller of the two sets (either one if they have the same size), and let $Y_t=[n]\setminus U_{2t}$. Then $X_t\cap Y_t=\emptyset$, and for $t<t'$ we have $X_t=x_i$ for some $i\le2t+1<2t'<M$, so $X_t\not\subseteq U_{2t'}$, that is, $X_t\cap Y_{t'}\neq\emptyset$. Fix $a\ge0$ and consider the indices $t$ with $|X_t|=a$. The two sets of a pair are disjoint and both have at least $a$ elements, so $|Y_t|\le n-2a$, and we may enlarge $Y_t$ to a set of size exactly $n-2a$ by adding elements of the larger set of the pair; this preserves both properties. By the skew version of Bollobás's two families theorem, due to Frankl~\cite{Frankl82} and Lovász~\cite{Lovasz77} (see also~\cite[Cor.~4.4]{ScottWilmer21}), there are at most $\binom{n-a}{a}$ such indices. Summing over $a$ gives $h\le\sum_{a\ge0}\binom{n-a}{a}=F_{n+1}$, so $M\le2F_{n+1}$.
\end{proof}

For large $n$, the runs of \cref{thm:chain} are much longer than $2F_{n+1}$, so they are not centred. Correspondingly, the regions that we reorient are pairwise disjoint and are not faces through a common vertex, and \cref{lem:surgery} is what allows us to reorient them.

\subsection{Order-regular matrices}\label{sec:OR}

A $0/1$-matrix with rows $y_0,\dots,y_{q-1}\in\{0,1\}^n$ is \emph{order-regular} if for all $0\le i<j\le q-1$ there is a column $k$ with
\[
  y_{i,k}\neq y_{i+1,k}=y_{j,k}=y_{j+1,k},\qquad\text{where }y_q:=y_{q-1}.
\]
For a run $x_0,\dots,x_M$ and $i<j\le M$, the coordinates that are fixed in both $\bar O_i$ and $O_j$ are those in $S_i\setminus S_j$, with the values of $x_i$ and $x_j$, respectively; and a coordinate $k\in S_i\setminus S_j$ with $x_{i,k}\neq x_{j,k}$ is exactly a column as required, since $x_{i+1,k}\neq x_{i,k}$ and $x_{j+1,k}=x_{j,k}$ (put $x_{M+1}=x_M$). So \cref{lem:chain}(ii) says that the vertices of a run form an order-regular matrix~\cite{Hansen12,GHDJ17}, and $\OR(n)\ge H(n)+1$. \Cref{thm:main} thus implies
\[
  \OR(n)\ \ge\ 2^{\,n-O(n^{2/3}(\log n)^{1/3})}.
\]
Order-regularity alone is much easier to achieve than realizability, and a direct construction gives $\OR(n)\ge2^{\,n-O(\log n)}$. We only sketch it. List the $2^{d-1}$ binary words $u=(u_0,\dots,u_d)$ with $u_0=u_d=0$ in reflected Gray order, and let row $i$ consist of the prefix $(u_0,\dots,u_{d-1})$ of the $i$th word if $i$ is even, and of its suffix $(u_1,\dots,u_d)$ if $i$ is odd; these are the data parts of $A_u$ and $B_u$ for $m=1$. Apart from at most two coordinates, consecutive rows then differ exactly in the positions where the word changes. Add $O(\log d)$ tag coordinates, in two palettes as above, that record the number of changes of the word, the sum of their positions, and the bits of the word at the at most two exceptional coordinates. For two rows with different tags, the tags provide the required column. For two rows with equal tags, it comes from a simple fact about two distinct words $u,v$ with the same number and the same sum of changes: some change of $u$ that is not a change of $v$ occurs at the start of a maximal run of positions in which $u$ and $v$ differ, and some at the end of such a run.

\subsection{The second-order term}

The loss of $O(n^{2/3}(\log n)^{1/3})$ in the exponent comes from three sources, which our choice of parameters balances. Each block wastes about $m+d$ of its $(m+1)d$ coordinates, on the boundary column of the arrays and on the control coordinates; prescribing the change vector wastes about $d\log(m+1)$ more; and the tags take $O(\log(LK))=O(md)$ coordinates. The construction is therefore asymptotic in nature: for small $n$ the bound of \cref{thm:main} is weak, and it exceeds $2^{n/2}$ only when $n$ is in the thousands. The tags can be made somewhat cheaper, for instance by colouring the words of even and of odd index separately, but we do not know whether the approach can be pushed to a loss of $O(\log n)$, as for order-regular matrices.

\section{Conclusion and open problems}\label{sec:conclusion}

We have shown that \BA can make $2^{n-o(n)}$ jumps on $n$-dimensional AUSOs, so that the exponential base of its worst-case running time is $2$, matching the trivial upper bound. The main new tools are a gadget whose control coordinates force all directed paths between selected vertices to follow one prescribed pattern, and the observation that bijectivity of the outmap is all that has to be preserved when an acyclic orientation is modified on convex regions. Some questions remain.

\begin{enumerate}[label=\arabic*.,leftmargin=*]
  \item \emph{The second-order term.} Is $H(n)=2^n/n^{\Theta(1)}$? The lower bound loses a factor $2^{O(n^{2/3}(\log n)^{1/3})}$, whereas order-regularity alone allows $2^{n-O(\log n)}$ rows. It would also be interesting to determine $H(n)$ exactly in small dimensions; for instance, we could verify $H(6)=18$ but $H(7)$ is not known.
  \item \emph{MDPs and games.} Are there MDPs with two actions per state, or turn-based stochastic games with binary choices, on which Howard's algorithm makes $2^{n-o(n)}$ iterations? For deterministic MDPs, the bound of Goenka et al.~\cite{Goenka26} rules this out, so such a construction would have to use randomness in the transitions in an essential way.
\end{enumerate}



\begin{thebibliography}{99}
\small

\bibitem{Fearnley10}
J.~Fearnley.
\newblock Exponential lower bounds for policy iteration.
\newblock In \emph{Proc.\ 37th International Colloquium on Automata, Languages and Programming (ICALP)}, LNCS 6199, pages 551--562, 2010.

\bibitem{Frankl82}
P.~Frankl.
\newblock An extremal problem for two families of sets.
\newblock \emph{European Journal of Combinatorics}, 3(2):125--127, 1982.

\bibitem{Friedmann09}
O.~Friedmann.
\newblock An exponential lower bound for the parity game strategy improvement algorithm as we know it.
\newblock In \emph{Proc.\ 24th IEEE Symposium on Logic in Computer Science (LICS)}, pages 145--156, 2009.

\bibitem{Gaertner02}
B.~Gärtner.
\newblock The random-facet simplex algorithm on combinatorial cubes.
\newblock \emph{Random Structures \& Algorithms}, 20(3):353--381, 2002.

\bibitem{GaertnerRuest05}
B.~Gärtner and L.~Rüst.
\newblock Simple stochastic games and {P}-matrix generalized linear complementarity problems.
\newblock In \emph{Proc.\ 15th International Symposium on Fundamentals of Computation Theory (FCT)}, LNCS 3623, pages 209--220, 2005.

\bibitem{GHDJ17}
B.~Gerencsér, R.~Hollanders, J.-C. Delvenne, and R.~M. Jungers.
\newblock A complexity analysis of policy iteration through combinatorial matrices arising from unique sink orientations.
\newblock \emph{Journal of Discrete Algorithms}, 44:21--38, 2017.

\bibitem{Goenka26}
R.~Goenka, E.~Gupta, S.~Khyalia, and S.~Kalyanakrishnan.
\newblock Upper bounds for all and max-gain policy iteration algorithms on deterministic {MDP}s.
\newblock \emph{Mathematics of Operations Research}, 51(1):806--828, 2026.

\bibitem{Hansen12}
T.~D. Hansen.
\newblock \emph{Worst-case Analysis of Strategy Iteration and the Simplex Method}.
\newblock PhD thesis, Aarhus University, 2012.

\bibitem{HMZ13}
T.~D. Hansen, P.~B. Miltersen, and U.~Zwick.
\newblock Strategy iteration is strongly polynomial for 2-player turn-based stochastic games with a constant discount factor.
\newblock \emph{Journal of the ACM}, 60(1):1:1--1:16, 2013.

\bibitem{HPZ14}
T.~D. Hansen, M.~Paterson, and U.~Zwick.
\newblock Improved upper bounds for {R}andom-{E}dge and {R}andom-{J}ump on abstract cubes.
\newblock In \emph{Proc.\ 25th ACM-SIAM Symposium on Discrete Algorithms (SODA)}, pages 874--881, 2014.

\bibitem{Hollanders15}
R.~Hollanders.
\newblock \emph{Decision Making in Large Stochastic and Adversarial Environments: A Complexity Analysis of Policy Iteration}.
\newblock PhD thesis, Université catholique de Louvain, 2015.

\bibitem{HGDJ16}
R.~Hollanders, B.~Gerencsér, J.-C. Delvenne, and R.~M. Jungers.
\newblock Improved bound on the worst case complexity of policy iteration.
\newblock \emph{Operations Research Letters}, 44(2):267--272, 2016.

\bibitem{Howard60}
R.~A. Howard.
\newblock \emph{Dynamic Programming and Markov Processes}.
\newblock MIT Press, 1960.

\bibitem{Lovasz77}
L.~Lovász.
\newblock Flats in matroids and geometric graphs.
\newblock In \emph{Combinatorial Surveys (Proc.\ Sixth British Combinatorial Conference)}, pages 45--86. Academic Press, 1977.

\bibitem{MansourSingh99}
Y.~Mansour and S.~Singh.
\newblock On the complexity of policy iteration.
\newblock In \emph{Proc.\ 15th Conference on Uncertainty in Artificial Intelligence (UAI)}, pages 401--408, 1999.

\bibitem{MatousekSzabo06}
J.~Matou{{\v{s}}}ek and T.~Szabó.
\newblock {RANDOM} {EDGE} can be exponential on abstract cubes.
\newblock \emph{Advances in Mathematics}, 204(1):262--277, 2006.

\bibitem{SchurrSzabo04}
I.~Schurr and T.~Szabó.
\newblock Finding the sink takes some time: An almost quadratic lower bound for finding the sink of unique sink oriented cubes.
\newblock \emph{Discrete \& Computational Geometry}, 31(4):627--642, 2004.

\bibitem{SchurrSzabo05}
I.~Schurr and T.~Szabó.
\newblock Jumping doesn't help in abstract cubes.
\newblock In \emph{Proc.\ 11th Conference on Integer Programming and Combinatorial Optimization (IPCO)}, LNCS 3509, pages 225--235, 2005.

\bibitem{ScottWilmer21}
A.~Scott and E.~Wilmer.
\newblock Combinatorics in the exterior algebra and the {B}ollobás two families theorem.
\newblock \emph{Journal of the London Mathematical Society}, 104(4):1812--1839, 2021.

\bibitem{StickneyWatson78}
A.~Stickney and L.~Watson.
\newblock Digraph models of {B}ard-type algorithms for the linear complementarity problem.
\newblock \emph{Mathematics of Operations Research}, 3(4):322--333, 1978.

\bibitem{SzaboWelzl01}
T.~Szabó and E.~Welzl.
\newblock Unique sink orientations of cubes.
\newblock In \emph{Proc.\ 42nd IEEE Symposium on Foundations of Computer Science (FOCS)}, pages 547--555, 2001.

\bibitem{WilliamsonHoke88}
K.~Williamson Hoke.
\newblock Completely unimodal numberings of a simple polytope.
\newblock \emph{Discrete Applied Mathematics}, 20(1):69--81, 1988.

\bibitem{Ye11}
Y.~Ye.
\newblock The simplex and policy-iteration methods are strongly polynomial for the {M}arkov decision problem with a fixed discount rate.
\newblock \emph{Mathematics of Operations Research}, 36(4):593--603, 2011.

\end{thebibliography}
\end{document}